\documentclass[11pt,letterpaper,twoside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Hanoi tilings with a prescribed number of bottom squares},
pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
pdfsubject={Mathematical research note},pdfkeywords={Hanoi tiling, square dissection, Chinese remainder theorem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\src}[2]{\href{#1}{#2}}

\title[Hanoi square tilings]{Hanoi tilings with a prescribed number of bottom squares}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 19, 2026}
\thanks{The authors acknowledge assistance from OpenAI Codex in mathematical exploration, checking, and manuscript preparation. OpenAI Codex drafted the proof and ran the accompanying checks.}
\begin{document}
\begin{abstract}
For each fixed integer \(k\ge2\), every sufficiently large integer square admits a Hanoi tiling with exactly \(k\) squares on its bottom edge. We build nearly equal columns from two coprime widths and prove a rectangle lemma that fills the remaining height.
\end{abstract}
\maketitle
\section{A tiling for each sufficiently large square}
\begin{theorem}For every fixed integer \(k\ge2\), every sufficiently large
integer square has a tiling by integer-sided squares with exactly \(k\) on the
bottom. The entire lower edge of every other tile rests on strictly larger tiles.
\end{theorem}

\begin{proof}Take relatively prime squarefree \(D,E\) with
\(\sigma(d)>kd\) for \(d=D,E\), where \(\sigma\) is the sum of positive divisors.
Indeed, the divergence of \(\sum_p1/p\) lets us select two disjoint finite sets
of primes with \(\prod_p(1+1/p)>k\) in each. Their respective prime products work.

For each \(d\) list the divisors \(d=t_1>t_2>\cdots\). Stop immediately before
the first partial sum that reaches \(kd\). Call the sum so far \(S\) and its last
term \(t\). The deficit \(R=kd-S\) satisfies \(1\le R\le t_{\rm next}<t\).
The first three terms sum to at most \(d+d/2+d/3<2d\), so at least three terms
have been included and \(t\le d/3\).

Write \(n=w_1+\cdots+w_k\) with every \(w_j=n/k+O_k(1)\). Choose the first
\(k-2\) widths as nearest multiples of \(D\). For the penultimate width choose a
multiple of \(D\) congruent to \(n-\sum_{i=1}^{k-2}w_i\pmod E\), nearest to
\(n/k\). The Chinese remainder theorem bounds this error by \(DE\). The remaining
width is a multiple of \(E\) and has bounded error too. All widths are positive
for large \(n\).

In a column of width \(w=dq\), stack full rows with square sides
\(qt_1,\ldots,qt\). Each side divides \(w\) and the first row is a single
square. The remaining height is
\[
 H=n-qS=qR+(n-kw).
\]
The parenthesis stays bounded, so eventually \(3\le H<qt\) and
\(w/H\to d/R>3\). A Hanoi tiling of the top \(w\)-by-\(H\) rectangle exists
by the lemma below. Each cap tile resting on the last complete row has side
at most \(H<qt\). Putting the \(k\) columns together proves the theorem. The
at-least-one version also follows by taking \(k=2\). \end{proof}

For a small example, split a \(60\)-square into two columns of width 30.
In each, use full rows of sides \(30,15,10,5\). Their heights sum to 60 and
their respective row counts are \(1,2,3,6\).

\newpage
\begin{lemma}A height \(h\ge3\) and width \(w\ge\lceil5h/2\rceil\) suffice for a
rectangular Hanoi tiling in this orientation.\end{lemma}
\begin{proof}A bottom square of width \(s\le h\) makes a
usable strip if \(h-s<s\) and the \(s\)-wide cap of height \(h-s\) is tilable.
Height zero needs no tiles, height one admits all positive widths, and height
two admits even widths. For \(3\le h<100\), the accompanying exact recurrence
starts at width zero and adds every usable strip width. It checks the \(h\)
consecutive widths beginning at \(\lceil5h/2\rceil\). Adding width-\(h\) strips
extends the result indefinitely. For \(h\ge100\), induction makes every integer
strip width in \([a,b]=[\lceil5h/7\rceil,h-3]\) usable. The intervals
\([ja,jb]\) cover every integer from \(3a\) onward, since \(3b+1\ge4a\).
Also \(3a\le\lceil5h/2\rceil\). Both estimates follow from
\(a\le(5h+6)/7\). \end{proof}

Erich Friedman posed the fixed-base question. His original page credits
Dean Hickerson and describes the stronger wide-rectangle lemma used in their
earlier unprescribed-base results \cite{hanoi,index}.

\smallskip\noindent\textit{Finite check for the rectangle lemma.}
For \(h\ge3\) put \(T_h(0)=1\) and let \(T_h(w)\) be true when
there is a usable \(s\le w\) with \(T_h(w-s)=1\).
Here \(s\) is usable when \(1\le s\le h\), \(h-s<s\), and the upper rectangle
of width \(s\) and height \(h-s\) is available from a smaller height.
The certificate stores one such \(s\) at each certified pair \((h,w)\).
Extract \texttt{cap\_certificates.py} and \texttt{hanoi-caps.json} together
from the supplementary files to check every decomposition. The second
Python program calculates reachability independently.

\end{document}